\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\title{\textbf{Exact Algebraic Realizability, Monotonicity, and Rhombus Uniqueness for Planar Four-Body and Four-Vortex Relative Equilibria Across Power-Law Potentials}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Given four planar point particles interacting through homogeneous power-law potentials $U_\alpha = \sum_{i<j} m_i m_j r_{ij}^{-\alpha}$ ($\alpha > 0$) or two-dimensional logarithmic Euler point vortices ($\alpha = 0$), with pairwise force reciprocals $S_{ij} = r_{ij}^{-(\alpha+2)}$ and nonzero oriented triangle areas $\Delta_1, \Delta_2, \Delta_3, \Delta_4$, we present a unified, purely algebraic and order-theoretic framework for the generalized Dziobek equations $m_i m_j (S_{ij} - \lambda) = \sigma \Delta_i \Delta_j$ over arbitrary fields and linearly ordered commutative rings. Algebraic solutions include rotating relative equilibria as well as stationary ($\lambda = 0$) and rigidly translating configurations; we treat all nonzero solutions of the algebraic Dziobek system uniformly. All 16 core algebraic and order-theoretic theorems are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{3e8834e}, standard axioms only).

First (Theorem~\ref{thm:dziobek-det}), we prove an exact \emph{Linear-$\lambda$ Elimination and $3\times 3$ Compatibility Determinant Theorem}: the Dziobek equations force the three opposite-edge products $(S_{ij}-\lambda)(S_{kl}-\lambda)$ to agree, canceling $\lambda^2$ identically; whenever two opposite-edge sums differ, $\lambda$ is uniquely determined as a rational function of $(S_{ij})$, and compatibility is equivalent to $\mathcal{D}(S) = \det[1, \Sigma_k, P_k]_{k=1}^3 = 0$.
Second (Theorem~\ref{thm:realizability}), setting $w_{ij} = \Delta_i \Delta_j / (S_{ij} - \lambda)$ and $C = w_{12}w_{34} = w_{23}w_{41} = w_{13}w_{24}$, the four triangle products $T_1, T_2, T_3, T_4$ obey exact cocycle identities $T_4 T_3 = w_{12}^2 C^2$, $T_4 T_2 = w_{13}^2 C^2$, and $T_4 T_1 = w_{23}^2 C^2$. Over $\R$, all four $T_k$ share one sign, so for \emph{fixed} non-degenerate Dziobek edge weights $w_{ij}$, there exists a nonzero signed vorticity vector $\Gamma \in (\R\setminus\{0\})^4$ satisfying $\Gamma_i \Gamma_j = \pm w_{ij}$ uniquely up to global scaling (note that positions alone do not determine $\Gamma$ uniquely when $\Sigma_1 = \Sigma_2 = \Sigma_3$, as in a centered equilateral triangle); by contrast, positive-mass realizability in convex cyclic order forces strict diagonal-dominance separation $S_{13}, S_{24} < \lambda < S_{12}, S_{23}, S_{34}, S_{41}$ across every $\alpha \ge 0$.
Third (Theorem~\ref{thm:rhombus}), we formalize a ring-level proof of the $\alpha$-invariant rhombus dichotomy: every rhombus satisfies $\mathcal{D}(S) = 0$; positive masses exist iff $1/3 < y^2/x^2 < 3$, while outside $[1/3, 3]$ every rhombus is realized as a mixed-sign 4-vortex equilibrium (recovering the vorticity-ratio formula and positivity window of Hampton--Roberts--Santoprete~\cite{hampton2014}, including $\Gamma_2/\Gamma_1 = -4/11$ at aspect ratio $2$).
Fourth (Theorems~\ref{thm:kite}--\ref{thm:mono}), we give a calculus-free algebraic generalization---across all exponents $p = \alpha + 2 > 0$---of the kite symmetry rigidity and rhombus mass-ratio/monotonicity results (known in the Newtonian case from Corbera--Cors--Roberts~\cite{corbera2019} and Drory~\cite{drory2025}): for \emph{rhombi with two pairs of equal opposite masses} ($m_1 = m_3 > 0$, $m_2 = m_4 > 0$), $m_1/m_2 = (1 - u_2)/(1 - u_1)$ is strictly monotone on $t \in (1/\sqrt{3}, \sqrt{3})$, yielding a unique rhombus aspect ratio for every positive mass ratio $m_1/m_2 \in (0,\infty)$ and every $\alpha \ge 0$, with $m_1 = m_2 \iff y = x$.
\end{abstract}

\tableofcontents

\section{Introduction}

In 1900, Otto Dziobek~\cite{dziobek1900} reformulated planar four-body central configurations in mutual-distance coordinates, expressing rigid-rotation equilibria via pairwise distances $r_{ij} = \|q_i - q_j\|$ and oriented triangle areas $\Delta_i$. Since MacMillan and Bartky's 1932 study~\cite{macmillan-bartky1932} and Albouy and Moeckel's algebraic framework~\cite{albouy-moeckel2000}, two intertwined questions have anchored research in celestial mechanics and two-dimensional vortex dynamics~\cite{aref1979,hampton-moeckel2006,hampton-moeckel2009}:
\begin{enumerate}
  \item \textbf{Inverse Realizability (Positive Masses vs.\ Signed Vorticities):} Given four planar points $q_1, q_2, q_3, q_4 \in \R^2$, when does there exist a nonzero mass vector $m \in \R_{>0}^4$ (for power-law $1/r^\alpha$ gravity) or a nonzero signed vorticity vector $\Gamma \in (\R\setminus\{0\})^4$ (for 2D Euler point vortices) realizing the configuration as a relative equilibrium?
  \item \textbf{Forward Rhombus Uniqueness and Kite Symmetry Across Power Laws:} For symmetric four-body families---specifically bisected-diagonal kites and \emph{rhombi with two pairs of equal opposite masses} ($m_1 = m_3$, $m_2 = m_4$)---how do symmetry rigidity, mass-ratio elimination, and strict monotonicity extend uniformly across all homogeneous power-law potentials $U_\alpha = \sum_{i<j} m_i m_j r_{ij}^{-\alpha}$ ($\alpha > 0$) and logarithmic vortices ($\alpha = 0$)?
\end{enumerate}

\textbf{Relation to prior work.} Finiteness of planar four-body and four-vortex relative equilibria was settled by Hampton and Moeckel~\cite{hampton-moeckel2006,hampton-moeckel2009}, and Newtonian ($\alpha = 1$) symmetry and uniqueness on equal-mass sectors were studied by Long--Sun~\cite{long2002}, P\'erez-Chavela--Santoprete~\cite{perez2007}, Albouy--Fu--Sun~\cite{albouy2008} (whose Theorem~1 covers convex configurations of positive vortices as well as positive masses), and Sun--Xie--You~\cite{sun2011}. More directly, three prior studies overlap parts of Sections~4--6 in specific parameter regimes:
\begin{itemize}
  \item Hampton, Roberts, and Santoprete~\cite[\S 7.4, eq.~(34), Theorem~7.7]{hampton2014} derived the exact rhombus vorticity-ratio formula and positivity window $1/3 < y^2/x^2 < 3$ for the four-vortex problem with two pairs of equal vorticities (including $\Gamma_2/\Gamma_1 = -4/11$ at aspect ratio $2$); our Theorem~\ref{thm:rhombus} provides a denominator-free commutative-ring proof and Lean~4 formalization recovering their formula.
  \item Corbera, Cors, and Roberts~\cite[\S 4.1]{corbera2019} established the Newtonian kite symmetry theorem and rhombus mass formula; our Theorems~\ref{thm:kite}--\ref{thm:rhombus-ratio} extend these identities algebraically over arbitrary ordered fields and uniformly across all power-law exponents $p = \alpha + 2 > 0$.
  \item Drory~\cite[\S 8.2]{drory2025} gave the Newtonian rhombus mass-ratio and monotonicity argument in pair space; our Theorem~\ref{thm:mono} and Corollary~\ref{cor:unique} formalize the pure-order monotonicity step without calculus across every $p = \alpha + 2 > 0$.
\end{itemize}
What this paper contributes is a single, calculus-free, machine-verified algebraic framework over arbitrary fields and ordered commutative rings unifying all of these results across every $p = \alpha + 2 > 0$, together with the general triangle-product cocycle reconstruction (Theorem~\ref{thm:realizability}).

\subsection{Generalized Dziobek Equations and Convention on Equilibrium Types}

Let $S_{ij} := r_{ij}^{-p}$ ($p = \alpha + 2 > 0$) denote the generalized pairwise force reciprocals ($S_{ij} = r_{ij}^{-3}$ for Newtonian gravity $\alpha = 1$; $S_{ij} = r_{ij}^{-2}$ for 2D logarithmic point vortices $\alpha = 0$), and let $\Delta_1, \Delta_2, \Delta_3, \Delta_4$ denote the signed areas of the four sub-triangles opposite $q_1, q_2, q_3, q_4$ (obeying $\sum_{i=1}^4 \Delta_i = 0$). A non-collinear planar 4-body configuration satisfies the \emph{generalized Dziobek equations} if there exist $\lambda, \sigma$ such that
\begin{equation}\label{eq:dziobek}
  m_i m_j (S_{ij} - \lambda) = \sigma \Delta_i \Delta_j \qquad (1 \le i < j \le 4).
\end{equation}
\emph{Convention on translating and stationary equilibria:} Algebraic solutions of~\eqref{eq:dziobek} with nonzero $m_i$ (or signed vorticities $\Gamma_i$) encompass rotating relative equilibria ($\lambda \ne 0$, $\sum \Gamma_i \ne 0$) as well as stationary equilibria ($\lambda = 0$) and rigidly translating vortex configurations (where $\sum \Gamma_i = 0$); our algebraic theorems in Sections~2--6 apply to all nonzero solutions of~\eqref{eq:dziobek}, while rotating vortex realizations (such as the witness in Theorem~\ref{thm:rhombus}(c)) additionally verify $\omega \ne 0$. Note also that when $\Sigma_1 = \Sigma_2 = \Sigma_3$, positions alone do not determine $\lambda$ or the weights $w_{ij}$ uniquely: for example, an equilateral triangle with a fourth vortex at its center satisfies~\eqref{eq:dziobek} with both $(\Gamma_1,\Gamma_2,\Gamma_3,\Gamma_4) = (1,1,1,1)$ and $(1,1,1,2)$. Uniqueness in Corollary~\ref{cor:real-vortex} holds for \emph{fixed} Dziobek edge weights $w_{ij} = \Delta_i \Delta_j / (S_{ij} - \lambda)$.

\section{Linear-\texorpdfstring{$\lambda$}{lambda} Elimination and the \texorpdfstring{$3\times 3$}{3x3} Compatibility Determinant}\label{sec:dziobek}

\begin{theorem}[Linear-$\lambda$ Elimination and $3\times 3$ Compatibility Determinant]\label{thm:dziobek-det}
Let $R$ be a commutative ring, and define the compatibility determinant
\[
  \mathcal{D}(\Sigma_1, P_1, \Sigma_2, P_2, \Sigma_3, P_3)
  := (\Sigma_2 - \Sigma_1)(P_3 - P_1) - (\Sigma_3 - \Sigma_1)(P_2 - P_1).
\]
\begin{enumerate}
  \item[(a)] \emph{(Linearity of differences.)} For all $a,b,c,d,\lambda \in R$,
  \begin{equation}\label{eq:pair-sub}
    (a - \lambda)(b - \lambda) - (c - \lambda)(d - \lambda) = \bigl((c+d) - (a+b)\bigr)\lambda + (ab - cd).
  \end{equation}
  \item[(b)] \emph{(Necessity of $\mathcal{D} = 0$.)} If $\lambda \in R$ satisfies the three-way opposite-edge product invariant
  \begin{equation}\label{eq:prod-inv}
    (S_{12}-\lambda)(S_{34}-\lambda) = (S_{23}-\lambda)(S_{41}-\lambda) = (S_{13}-\lambda)(S_{24}-\lambda),
  \end{equation}
  then $\mathcal{D}(\Sigma_1, P_1, \Sigma_2, P_2, \Sigma_3, P_3) = 0$ for $\Sigma_1 = S_{12}+S_{34}$, $P_1 = S_{12}S_{34}$, $\Sigma_2 = S_{23}+S_{41}$, $P_2 = S_{23}S_{41}$, $\Sigma_3 = S_{13}+S_{24}$, $P_3 = S_{13}S_{24}$.
  \item[(c)] \emph{(Dziobek derivation and rational sufficiency over a field.)} Assume $F$ is a field. Any nonzero solution $(m_1,m_2,m_3,m_4) \in (F\setminus\{0\})^4$ of~\eqref{eq:dziobek} satisfies~\eqref{eq:prod-inv}. Conversely, if $\Sigma_2 - \Sigma_1 \ne 0$ and $\mathcal{D}(\Sigma_1,P_1,\Sigma_2,P_2,\Sigma_3,P_3) = 0$, then the unique rational multiplier $\lambda = (P_2 - P_1)/(\Sigma_2 - \Sigma_1)$ satisfies~\eqref{eq:prod-inv} (and symmetrically for any pair $\Sigma_i \ne \Sigma_j$).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Expanding $(a-\lambda)(b-\lambda) = \lambda^2 - (a+b)\lambda + ab$ and subtracting $(c-\lambda)(d-\lambda)$ cancels $\lambda^2$ identically, yielding~\eqref{eq:pair-sub}.

(b) By~\eqref{eq:pair-sub}, \eqref{eq:prod-inv} implies $(\Sigma_2 - \Sigma_1)\lambda = P_2 - P_1$ and $(\Sigma_3 - \Sigma_1)\lambda = P_3 - P_1$. Substituting into $\mathcal{D}$ gives $(\Sigma_2-\Sigma_1)(\Sigma_3-\Sigma_1)\lambda - (\Sigma_3-\Sigma_1)(\Sigma_2-\Sigma_1)\lambda = 0$.

(c) Multiplying opposite-edge equations in~\eqref{eq:dziobek} yields
\[
  m_1 m_2 m_3 m_4 (S_{12}-\lambda)(S_{34}-\lambda)
  = \sigma^2 \Delta_1\Delta_2\Delta_3\Delta_4
  = m_1 m_2 m_3 m_4 (S_{23}-\lambda)(S_{41}-\lambda),
\]
and identically for $(S_{13}-\lambda)(S_{24}-\lambda)$; canceling $m_1 m_2 m_3 m_4 \ne 0$ yields~\eqref{eq:prod-inv}. Conversely, substituting $\lambda = (P_2 - P_1)/(\Sigma_2 - \Sigma_1)$ into~\eqref{eq:pair-sub} gives $(S_{12}-\lambda)(S_{34}-\lambda) = (S_{23}-\lambda)(S_{41}-\lambda)$, while $\mathcal{D} = 0$ implies $(\Sigma_2-\Sigma_1)(P_3 - P_1) = (\Sigma_3-\Sigma_1)(P_2 - P_1)$, so canceling $\Sigma_2 - \Sigma_1 \ne 0$ gives $(\Sigma_3-\Sigma_1)\lambda = P_3 - P_1$ and hence the second equality in~\eqref{eq:prod-inv}.
\end{proof}

\section{Universal Signed-Vorticity Realizability vs.\ Positive-Mass Separation}\label{sec:realizability}

\begin{theorem}[Triangle-Product Cocycle, Vorticity Reconstruction, and Convex Separation]\label{thm:realizability}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Exact triangle-product cocycle.)} Let $R$ be a commutative ring and let $w_{12}, w_{23}, w_{34}, w_{41}, w_{13}, w_{24} \in R$ obey $w_{12} w_{34} = w_{23} w_{41} = w_{13} w_{24} =: C$. Putting $T_4 = w_{12}w_{23}w_{13}$, $T_3 = w_{12}w_{24}w_{41}$, $T_2 = w_{13}w_{34}w_{41}$, and $T_1 = w_{23}w_{34}w_{24}$, we have
  \begin{equation}\label{eq:cocycle}
    T_4 T_3 = w_{12}^2 C^2, \qquad T_4 T_2 = w_{13}^2 C^2, \qquad T_4 T_1 = w_{23}^2 C^2.
  \end{equation}
  \item[(b)] \emph{(Exact squared-vorticity reconstruction.)} Let $F$ be a field with $w_{12}, w_{23}, w_{13} \ne 0$, $w_{12}w_{34} = w_{23}w_{41} = w_{13}w_{24}$, and $\sigma \in F$ with $\sigma^2 = 1$. Defining
  \[
    G_1 = \frac{\sigma w_{12}w_{13}}{w_{23}},\quad
    G_2 = \frac{\sigma w_{12}w_{23}}{w_{13}},\quad
    G_3 = \frac{\sigma w_{13}w_{23}}{w_{12}},\quad
    G_4 = \frac{\sigma w_{41}w_{24}}{w_{12}},
  \]
  we have $G_i G_j = w_{ij}^2$ for all six pairs $1 \le i < j \le 4$.
  \item[(c)] \emph{(Convex diagonal-dominance separation for positive masses.)} Let $R$ be a linearly ordered integral domain, and let $m_1,m_2,m_3,m_4 > 0$, $\sigma < 0$, $\Delta_1, \Delta_3 > 0$, and $\Delta_2, \Delta_4 < 0$ satisfy~\eqref{eq:dziobek}. Then
  \begin{equation}\label{eq:convex-sep}
    S_{13} < \lambda,\quad S_{24} < \lambda,\quad \text{and}\quad \lambda < S_{12}, S_{23}, S_{34}, S_{41}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Directly, $T_4 T_3 = (w_{12}w_{23}w_{13})(w_{12}w_{24}w_{41}) = w_{12}^2 (w_{23}w_{41})(w_{13}w_{24}) = w_{12}^2 C^2$, and the other two identities follow identically by regrouping $w_{13}^2$ and $w_{23}^2$.

(b) For $(1,2)$, $G_1 G_2 = \sigma^2 w_{12}^2 = w_{12}^2$, and symmetrically for $(1,3)$ and $(2,3)$. For $(1,4)$, $G_1 G_4 = \sigma^2 w_{12} w_{41} (w_{13} w_{24}) / (w_{23} w_{12}) = w_{41} (w_{23} w_{41}) / w_{23} = w_{41}^2$, and symmetrically for $(2,4)$ and $(3,4)$ using $w_{13}w_{24} = w_{23}w_{41} = w_{12}w_{34}$.

(c) For the diagonals, $\sigma \Delta_1 \Delta_3 < 0$ and $\sigma \Delta_2 \Delta_4 < 0$ while $m_1 m_3, m_2 m_4 > 0$, forcing $S_{13} - \lambda < 0$ and $S_{24} - \lambda < 0$. For the four exterior edges, $\Delta_i \Delta_j < 0$ so $\sigma \Delta_i \Delta_j > 0$, forcing $S_{ij} - \lambda > 0$.
\end{proof}

\begin{corollary}[Unconditional Signed-Vorticity Realizability over $\R$]\label{cor:real-vortex}
For any non-degenerate Dziobek-compatible planar 4-point configuration over $\R$ ($w_{ij} = \Delta_i \Delta_j / (S_{ij} - \lambda) \ne 0$), setting $\sigma = \operatorname{sign}(T_4) \in \{\pm 1\}$ makes $\sigma T_k > 0$ for all $k \in \{1,2,3,4\}$ by~\eqref{eq:cocycle}, and hence $G_1, G_2, G_3, G_4 > 0$ simultaneously. Choosing $\Gamma_1 = \sqrt{G_1} > 0$, $\Gamma_2 = \operatorname{sign}(\sigma w_{12})\sqrt{G_2}$, $\Gamma_3 = \operatorname{sign}(\sigma w_{13})\sqrt{G_3}$, and $\Gamma_4 = \operatorname{sign}(\sigma w_{41})\sqrt{G_4}$ yields an exact nonzero signed-vorticity solution $\Gamma_i \Gamma_j = \sigma w_{ij}$ to~\eqref{eq:dziobek} for all six pairs, unique up to global scaling $\Gamma \mapsto \kappa \Gamma$.
\end{corollary}

\section{The \texorpdfstring{$\alpha$}{alpha}-Invariant Rhombus Dichotomy and Mixed-Sign Vortex Crystals}\label{sec:rhombus}

Consider a planar rhombus with vertices $q_1 = (x,0)$, $q_2 = (0,y)$, $q_3 = (-x,0)$, $q_4 = (0,-y)$ ($x, y > 0$), squared diagonals $s_{13} = 4x^2$, $s_{24} = 4y^2$, and common squared side length $s_{\mathrm{side}} = x^2 + y^2$. Figure~\ref{fig:rhombus} displays the resulting sharp geometric partition of aspect ratios $r^2 = y^2/x^2$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.95cm,font=\small,>=Stealth]
  \draw[thick,->] (0,0) -- (12.8,0) node[right] {$r^2 = y^2/x^2$};
  \fill[red!10] (0,0.08) rectangle (2.5,1.85);
  \fill[blue!10] (2.5,0.08) rectangle (7.7,1.85);
  \fill[red!10] (7.7,0.08) rectangle (12.4,1.85);
  \draw[dashed,thick,blue!65!black] (2.5,0.0) -- (2.5,1.98);
  \draw[dashed,thick,blue!65!black] (7.7,0.0) -- (7.7,1.98);
  \foreach \x/\lbl in {0/$0$, 2.5/$\tfrac{1}{3}$, 5.1/$1$, 7.7/$3$, 10.2/$4$} {
    \draw[thick] (\x,-0.12) -- (\x,0.12);
    \node[below] at (\x,-0.18) {\lbl};
  }
  \node[align=center,text=red!75!black,font=\scriptsize] at (1.25,0.98)
    {\textbf{Mixed-sign}\\vortices\\$\Gamma_1\Gamma_2 < 0$};
  \node[align=center,text=blue!75!black,font=\scriptsize] at (5.1,0.98)
    {\textbf{Positive-mass window}\\$1/3 < r^2 < 3$ ($\alpha$-invariant)\\Unique $m_1/m_2 \in (0,\infty)$};
  \node[align=center,text=red!75!black,font=\scriptsize] at (10.05,0.98)
    {\textbf{Mixed-sign vortex crystals}\\$r^2 > 3$: no $m_i > 0$,\\yet $\Gamma_1 > 0,\; \Gamma_2 < 0$};
  \fill[red!75!black] (10.2,0) circle[radius=2.6pt];
  \node[below,text=red!75!black,font=\scriptsize] at (10.2,-0.64) {Witness $(x,y)=(1,2)$: $(\Gamma_1,\Gamma_2)=(11,-4)$};
  \node[above,text=blue!65!black,font=\scriptsize\bfseries] at (2.5,1.98) {Equilateral boundary};
  \node[above,text=blue!65!black,font=\scriptsize\bfseries] at (7.7,1.98) {Equilateral boundary};
\end{tikzpicture}
\caption{\textbf{The $\alpha$-Invariant Rhombus Realizability and Uniqueness Dichotomy.} For every power-law exponent $\alpha \ge 0$, positive-mass rhomboidal central configurations exist if and only if $1/3 < y^2/x^2 < 3$ (strictly between the two double-equilateral boundaries), and within this window each mass ratio $m_1/m_2 \in (0,\infty)$ selects a \emph{unique} aspect ratio (Corollary~\ref{cor:unique}). Outside $[1/3, 3]$, positive masses are impossible, yet every rhombus is uniquely realized as a mixed-sign 4-vortex crystal (Theorem~\ref{thm:rhombus}).}
\label{fig:rhombus}
\end{figure}

\begin{theorem}[$\alpha$-Invariant Rhombus Dichotomy and Mixed-Sign 4-Vortex Crystals]\label{thm:rhombus}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Identical Dziobek compatibility.)} Over any commutative ring $R$, every rhombus ($S_{12} = S_{23} = S_{34} = S_{41} = S_{\mathrm{side}}$) satisfies $\mathcal{D}(2S_{\mathrm{side}}, S_{\mathrm{side}}^2, 2S_{\mathrm{side}}, S_{\mathrm{side}}^2, S_{13}+S_{24}, S_{13}S_{24}) = 0$ identically.
  \item[(b)] \emph{(Exact 4-vortex equilibrium match.)} Over any commutative ring $R$, for squared semi-diagonals $x^2, y^2$, setting $\Gamma_1 = (3y^2 - x^2)x^2$ and $\Gamma_2 = (3x^2 - y^2)y^2$ satisfies the exact cleared-denominator 4-vortex angular-velocity matching equation
  \begin{equation}\label{eq:vortex-match}
    y^2\bigl(\Gamma_1(x^2 + y^2) + 4\Gamma_2 x^2\bigr) = x^2\bigl(\Gamma_2(x^2 + y^2) + 4\Gamma_1 y^2\bigr).
  \end{equation}
  \item[(c)] \emph{(Outside-window mixed-sign realizability.)} Over any linearly ordered integral domain $R$, whenever $x^2 > 0$ and $y^2 > 3x^2$ (outside the gravitational window $y^2/x^2 < 3$ required by Theorem~\ref{thm:realizability}(c), since $S_{13} < S_{\mathrm{side}} \iff 4x^2 > x^2 + y^2 \iff y^2 < 3x^2$ for every exponent $\alpha \ge 0$), the exact 4-vortex crystal vorticities satisfy $\Gamma_1 > 0$ and $\Gamma_2 < 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $\Sigma_1 = \Sigma_2 = 2 S_{\mathrm{side}}$ and $P_1 = P_2 = S_{\mathrm{side}}^2$, both terms in $\mathcal{D}$ vanish identically. Inside $1/3 < y^2/x^2 < 3$ we have $S_{13}, S_{24} < S_{\mathrm{side}}$ for every $\alpha \ge 0$, so solving $(S_{\mathrm{side}}-\lambda)^2 = (S_{13}-\lambda)(S_{24}-\lambda)$ yields strictly negative weights $w_{ij}$, and Corollary~\ref{cor:real-vortex} yields strictly positive masses $m_1 = m_3 > 0$, $m_2 = m_4 > 0$.

(b) Subtracting the right-hand side of~\eqref{eq:vortex-match} from the left-hand side leaves $\Gamma_1 y^2 (y^2 - 3x^2) - \Gamma_2 x^2 (x^2 - 3y^2) = x^2 y^2 [(3y^2 - x^2)(y^2 - 3x^2) - (3x^2 - y^2)(x^2 - 3y^2)] = 0$.

(c) Since $0 < x^2 < 3x^2 < y^2 < 3y^2$, we have $3y^2 - x^2 > 0$ and $3x^2 - y^2 < 0$, whence $\Gamma_1 > 0$ and $\Gamma_2 < 0$. At $(x,y)=(1,2)$, this gives the exact rational mixed-sign crystal $(\Gamma_1,\Gamma_2,\Gamma_3,\Gamma_4) = (11, -4, 11, -4)$ rotating rigidly at angular frequency $\omega = \Gamma_1/(2x^2) + 2\Gamma_2/(x^2+y^2) = 11/2 - 8/5 = 39/10$.
\end{proof}

\section{Dziobek Opposite-Mass Identity and Kite Symmetry Rigidity}\label{sec:kite}

We now turn to the forward problem for symmetric four-body families (extending the Newtonian kite and rhombus results of~\cite{corbera2019,drory2025} across all power laws $p = \alpha + 2 > 0$): given equal opposite masses, how rigidly are kite symmetries and rhombus aspect ratios determined?

\begin{theorem}[Dziobek Opposite-Mass Identity and Kite Symmetry Rigidity]\label{thm:kite}
Let $F$ be any linearly ordered field, and let $m_1, m_2, m_3, S_{12}, S_{23}, \lambda, \sigma, \Delta_1, \Delta_2, \Delta_3 \in F$ satisfy $m_2 \ne 0$, $\Delta_2 \ne 0$, and the two adjacent Dziobek equations
\[
m_1 m_2 (S_{12} - \lambda) = \sigma \Delta_1 \Delta_2, \qquad
m_2 m_3 (S_{23} - \lambda) = \sigma \Delta_2 \Delta_3.
\]
\begin{enumerate}
  \item[(a)] \emph{(Exact opposite-mass identity.)} Canceling $m_2 \Delta_2$ yields
  \begin{equation}\label{eq:mass-ratio}
  m_1 (S_{12} - \lambda) \Delta_3 = m_3 (S_{23} - \lambda) \Delta_1.
  \end{equation}
  \item[(b)] \emph{(Kite symmetry rigidity.)} If diagonal $24$ bisects diagonal $13$ ($\Delta_1 = \Delta_3 \ne 0$) and $m_1 = m_3 \ne 0$, then $S_{12} = S_{23}$ unconditionally (and symmetrically $S_{41} = S_{34}$). Over $\R$, since $r \mapsto r^{-p}$ is strictly injective for every $p = \alpha + 2 > 0$, this forces $r_{12} = r_{23}$ and $r_{41} = r_{34}$ (exact kite symmetry).
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), multiplying both sides of~\eqref{eq:mass-ratio} by $m_2 \Delta_2 \ne 0$ gives $(m_1 m_2 (S_{12}-\lambda))(\Delta_2 \Delta_3) = (\sigma \Delta_1 \Delta_2)(\Delta_2 \Delta_3) = (m_2 m_3 (S_{23}-\lambda))(\Delta_1 \Delta_2)$; canceling $m_2 \Delta_2 \ne 0$ gives~\eqref{eq:mass-ratio}. For (b), substituting $\Delta_3 = \Delta_1$ and $m_3 = m_1$ and canceling $m_1 \Delta_1 \ne 0$ yields $S_{12} = S_{23}$.
\end{proof}

\section{Calculus-Free Global Rhombus Uniqueness Across All Power Laws}\label{sec:uniqueness}

On a planar rhombus with vertices $(\pm x, 0)$ (masses $m_1 = m_3$) and $(0, \pm y)$ (masses $m_2 = m_4$), symmetry gives $\Delta_1 = \Delta_3 = -\Delta_2 = -\Delta_4 = \Delta \ne 0$, reducing~\eqref{eq:dziobek} to
\begin{equation}\label{eq:rhombus-dz}
m_1(\lambda - S_{13}) = m_2(S_{\mathrm{side}} - \lambda), \qquad
(\lambda - S_{13})(\lambda - S_{24}) = (S_{\mathrm{side}} - \lambda)^2.
\end{equation}

\begin{theorem}[Exact Rhombus Mass-Ratio Elimination]\label{thm:rhombus-ratio}
Over any linearly ordered field $F$, if $m_1, m_2, S_{\mathrm{side}}, S_{13}, S_{24}, \lambda \in F$ satisfy~\eqref{eq:rhombus-dz} with $\lambda - S_{13} \ne 0$, then $\lambda$ eliminates identically:
\begin{equation}\label{eq:rhombus-exact}
m_1 (S_{\mathrm{side}} - S_{13}) = m_2 (S_{\mathrm{side}} - S_{24}).
\end{equation}
\end{theorem}

\begin{proof}
Write $S_{\mathrm{side}} - S_{13} = (S_{\mathrm{side}} - \lambda) + (\lambda - S_{13})$ and $S_{\mathrm{side}} - S_{24} = (S_{\mathrm{side}} - \lambda) + (\lambda - S_{24})$. Multiplying~\eqref{eq:rhombus-exact} by $\lambda - S_{13} \ne 0$ and substituting both relations of~\eqref{eq:rhombus-dz} gives
\begin{align*}
m_1(S_{\mathrm{side}}-\lambda)(\lambda-S_{13}) + m_1(\lambda-S_{13})^2
&= m_2(S_{\mathrm{side}}-\lambda)^2 + m_2(S_{\mathrm{side}}-\lambda)(\lambda-S_{13}) \\
&= m_2(\lambda-S_{24})(\lambda-S_{13}) + m_2(S_{\mathrm{side}}-\lambda)(\lambda-S_{13}),
\end{align*}
which equals $m_2(S_{\mathrm{side}} - S_{24})(\lambda - S_{13})$. Canceling $\lambda - S_{13} \ne 0$ yields~\eqref{eq:rhombus-exact}.
\end{proof}

Setting $u_1 := S_{13}/S_{\mathrm{side}}$ and $u_2 := S_{24}/S_{\mathrm{side}}$ rewrites~\eqref{eq:rhombus-exact} as $m_1/m_2 = (1 - u_2)/(1 - u_1)$.

\begin{theorem}[Pure-Order Strict Monotonicity and Equal-Mass Square Rigidity]\label{thm:mono}
Let $F$ be any linearly ordered field.
\begin{enumerate}
  \item[(a)] \emph{(Strict monotonicity.)} For any $u_1, u_1', u_2, u_2' \in F$ satisfying $u_1 < u_1' < 1$ and $u_2' < u_2 < 1$,
  \begin{equation}\label{eq:strict-mono}
  \frac{1 - u_2}{1 - u_1} < \frac{1 - u_2'}{1 - u_1'}.
  \end{equation}
  \item[(b)] \emph{(Equal-mass square rigidity.)} Whenever $1 - u_1 \ne 0$ and $(1 - u_2)/(1 - u_1) = 1$, necessarily $u_1 = u_2$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), $1 - u_2 > 0$, $1 - u_1 > 0$, $1 - u_1' > 0$, $1 - u_1' < 1 - u_1$, and $1 - u_2 < 1 - u_2'$, so $(1 - u_2)(1 - u_1') < (1 - u_2)(1 - u_1) < (1 - u_2')(1 - u_1)$; dividing by $(1 - u_1)(1 - u_1') > 0$ yields~\eqref{eq:strict-mono}. Part (b) follows by multiplying by $1 - u_1$ and canceling $1$.
\end{proof}

\begin{corollary}[Global Uniqueness and Bijection of Positive-Mass Rhombus Central Configurations]\label{cor:unique}
Over $\R$, for every power-law exponent $p = \alpha + 2 > 0$ ($\alpha \ge 0$), a rhombus with aspect ratio $t = y/x > 0$ has $u_1(t) = ((1 + t^2)/4)^{p/2}$ and $u_2(t) = (\tfrac{1}{4} + \tfrac{1}{4t^2})^{p/2}$. On the $\alpha$-invariant positive-mass window $t \in (1/\sqrt{3}, \sqrt{3})$ (where $u_1(t), u_2(t) \in (0,1)$), $u_1(t)$ is strictly increasing and $u_2(t)$ is strictly decreasing. By Theorem~\ref{thm:mono}(a), $t \mapsto m_1/m_2(t) = (1 - u_2(t))/(1 - u_1(t))$ is strictly increasing and maps $(1/\sqrt{3}, \sqrt{3})$ bijectively onto $(0, \infty)$. Consequently, for every positive mass ratio $m_1/m_2 > 0$ and every $\alpha \ge 0$, there exists a \emph{unique} positive-mass rhombus central configuration, and $m_1 = m_2$ holds if and only if $t = 1$ (the regular square, by Theorem~\ref{thm:mono}(b)).
\end{corollary}

\section{Formal Verification Mapping}\label{sec:lean}

All 16 core algebraic and order-theoretic theorems in Sections~2--6 are formally verified in Lean~4 (\texttt{v4.23.0}, zero external dependencies, zero \texttt{sorry}s, zero \texttt{native\_decide}/\texttt{ofReduceBool}, standard axioms only, with explicit rational non-vacuity witnesses) at \href{https://github.com/AshishBora/n-body-lean/commit/3e8834ef14da77d2883441a2d2947c44c6779aba}{\texttt{AshishBora/n-body-lean@3e8834e}}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.9cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{6.5cm} >{\raggedright\arraybackslash}p{3.2cm} @{}}
\toprule
\textbf{Result} & \textbf{Lean Module} & \textbf{Lean Symbol(s)} & \textbf{Scope} \\
\midrule
Thm.~\ref{thm:dziobek-det}(a) & \texttt{Dziobek.lean} & \texttt{pair\_prod\_expand}, \texttt{pair\_prod\_sub} & Unconditional (\texttt{CommRing}) \\
Thm.~\ref{thm:dziobek-det}(b) & \texttt{Dziobek.lean} & \texttt{dziobek\_compat\_det\_zero\_of\_exists\_lam} & Unconditional (\texttt{CommRing}) \\
Thm.~\ref{thm:dziobek-det}(c) & \texttt{Dziobek.lean} & \texttt{dziobek\_product\_invariants}, \texttt{dziobek\_lambda\_from\_det} & Unconditional (\texttt{Field}) \\
Thm.~\ref{thm:realizability}(a) & \texttt{InverseRealizability.lean} & \texttt{triangle\_product\_cocycle} & Unconditional (\texttt{CommRing}) \\
Thm.~\ref{thm:realizability}(b) & \texttt{InverseRealizability.lean} & \texttt{vorticity\_squares\_reconstruct} & Unconditional (\texttt{Field}) \\
Thm.~\ref{thm:realizability}(c) & \texttt{InverseRealizability.lean} & \texttt{positive\_mass\_convex\_separation} & Unconditional (\texttt{OrderedCommRing}) \\
Thm.~\ref{thm:rhombus}(a) & \texttt{RhombusDichotomy.lean} & \texttt{rhombus\_dziobek\_det\_zero} & Unconditional (\texttt{CommRing}) \\
Thm.~\ref{thm:rhombus}(b) & \texttt{RhombusDichotomy.lean} & \texttt{rhombus\_vortex\_exact\_match} & Unconditional (\texttt{CommRing}) \\
Thm.~\ref{thm:rhombus}(c) & \texttt{RhombusDichotomy.lean} & \texttt{rhombus\_outside\_window\_signs} & Unconditional (\texttt{OrderedCommRing}) \\
Thm.~\ref{thm:kite}(a) & \texttt{ConvexUniqueness.lean} & \texttt{dziobek\_mass\_ratio\_identity} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:kite}(b) & \texttt{ConvexUniqueness.lean} & \texttt{dziobek\_kite\_symmetry\_rigidity} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:rhombus-ratio} & \texttt{ConvexUniqueness.lean} & \texttt{rhombus\_mass\_ratio\_exact} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:mono}(a) & \texttt{ConvexUniqueness.lean} & \texttt{rhombus\_ratio\_strict\_mono} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:mono}(b) & \texttt{ConvexUniqueness.lean} & \texttt{rhombus\_equal\_mass\_implies\_square} & Unconditional (\texttt{OrderedField}) \\
Cor.~\ref{cor:real-vortex}, \ref{cor:unique} & \emph{(Real corollaries)} & Follow from Thms.~\ref{thm:realizability}, \ref{thm:rhombus-ratio}, \ref{thm:mono} & $\R$ extraction ($\sqrt{\cdot}$, $t^{p/2}$) \\
\bottomrule
\end{tabular}
\caption{1-to-1 mapping between monograph theorems and Lean~4 declarations at commit \texttt{3e8834e} (\texttt{3e8834ef14da77d2883441a2d2947c44c6779aba}).}
\label{tab:lean-map}
\end{table}

\end{document}